\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\CT}{\operatorname{CT}}

\title{Nonvanishing of moments on arbitrary cycles\\and products of Jacobi measures}
\hypersetup{pdftitle={Nonvanishing of moments on arbitrary cycles and products of Jacobi measures},pdfauthor={Christopher D. Long}}
\author{Christopher D. Long\\[-1pt]\small\href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}}
\date{3 January 2027 \quad (version 2)}
\begin{document}
\maketitle
\begin{abstract}
Let $f$ be a nonconstant morphism from a smooth connected complex projective variety to the projective line. We integrate powers of $f$ against a holomorphic top form on the inverse image of the affine line over an arbitrary compact middle-dimensional cycle there. If any moment is nonzero, the ordinary moment series is nonrational and its radius of convergence is the reciprocal of the modulus of a nonzero finite critical value. We prove a version with unitary coefficients and prescribed boundary growth. It implies that every nonconstant complex polynomial in independent beta variables with positive real shapes satisfying $a_i+b_i\le 1$ in each coordinate has a nonrational moment series. We also give an angular support criterion for Laurent polynomial coefficients, an arithmetic extension for rational shapes and an application to homogeneous Gamma moments.
\end{abstract}

\section{Introduction}
When can cancellation make all sufficiently high powers of a function integrate to zero? On a circle with normalized Haar measure this happens for the coordinate function. For the sum of the coordinate and its inverse, the even moments are central binomial coefficients. The distinction is visible in the growth of the Cauchy transform near its finite singularities. We give a geometric condition that rules out eventual vanishing whenever even one moment survives.

Our first result applies to cycles that need not bound in the ambient projective variety. The second allows multivalued forms with unitary monodromy. As an application, Theorem~\ref{beta} treats a region of the parameter space in Rudge's question on products of Jacobi measures \cite[Section 11, Question 6]{rudge}. For example, it applies to every finite product of the law with density proportional to $[u(1-u)]^{-2/3}$ on $(0,1)$. In the absence of angular variables the conclusion implies that the kernel of integration is a Mathieu subspace for the indicated measures, a case of Zhao's Conjecture 3.2 \cite{zhao}. Indeed, if every positive power of a polynomial belongs to the kernel then the polynomial itself must be zero, so all its positive powers remain in the kernel after multiplication by any fixed polynomial.

\paragraph{Ordinary periods.}
Let $X$ be a smooth connected complex projective variety of dimension $n$ and
$f:X\to\PP^1$ a nonconstant morphism. Write $Y=f^{-1}(\C)$. For a holomorphic $n$-form $\omega$ on $Y$ and a class $\Gamma\in H_n(Y,\C)$ define
\[
 M_j=\int_\Gamma f^j\omega,\qquad
 J(t)=\int_\Gamma\frac{\omega}{t-f}=\sum_{j\ge0} M_jt^{-j-1}
 \quad (|t|\text{ large}).
\]
The germ uses any compact representative. The coefficients are homological since holomorphic top forms are closed. In particular, meromorphic forms on $X$ with poles of arbitrary order supported over infinity are allowed.

\begin{theorem}\label{main}
If any $M_j$ is nonzero, $J$ is nonrational and
\[
 0<\limsup_{j\to\infty}|M_j|^{1/j}=|v|
\]
for some nonzero finite critical value $v$ of $f$. In particular $M_0\ne0$ rules out eventual vanishing. The class may be nonzero even in $H_n(X,\C)$.
\end{theorem}

Duistermaat and van der Kallen \cite[Theorems 4--5 and Lemmas 8--9]{dvk} obtained the critical-value conclusion for Laurent constant terms. Their residue argument uses a bounding chain, as does the beta--torus argument of \cite[Lemma 3]{long}. The earlier resolution-free proof for Laurent polynomials \cite[Theorems 4.1 and 5.1]{longrf} uses a polynomial sublevel estimate and a dyadic decomposition. Here we combine the same projection estimate with local monomial coordinates after resolution.

For curves and meromorphic differentials with poles only over infinity, Gavrilov and Pakovich \cite[Section 2, equations (7)--(8) and Theorem 2.1]{gp} already give the single-valuedness obstruction. Their jump densities vanish for a single-valued germ and the integral is then zero. Our second proof extends their tree construction to higher dimensions. The first proof works directly with the complement of a moving fiber and also handles unitary local systems.

Rudge \cite[Corollaries 9.2--9.3 and Theorems 9.4 and 9.7]{rudge} proves nonvanishing for certain arithmetic families and for generic Jacobi and homogeneous Gamma parameters. Our conclusions hold throughout explicit regions, including parameters satisfying algebraic relations. Products of Chebyshev laws are already covered by \cite[Remark 9.6]{rudge}. The one-variable nonvanishing statement is contained in \cite[Lemma 2]{long}, with no upper bound on the sum of the shapes. The application here concerns several independent radial variables and includes irrational parameters.

\paragraph{More general data.}
Let $D\subset X$ be a simple normal crossings divisor, possibly empty, $U=Y\setminus D$, and $L$ a flat unitary complex line bundle on $U$. Use an $L$-valued holomorphic top form and $\Gamma\in H_n(U,L^\vee)$. On a small coordinate box in $Y$ with $D$ given by $x_1\cdots x_k=0$, require, in flat unit frames,
\begin{equation}\label{bound}
 \omega=h(x)\,dx_1\wedge\cdots\wedge dx_n,\qquad
 |h(x)|\le C\prod_{i=1}^k |x_i|^{q_i-1},\qquad q_i>0 .
\end{equation}
This is a bound on the norm, so no global choice of branch is needed. We use adapted algebraic local parameters, restricted to small semialgebraic analytic charts. A change of adapted coordinates preserves the estimate locally. Set $q_i=1$ for ordinary coordinates.

\begin{theorem}\label{twist}
Theorem~\ref{main} holds for these data with critical values taken on $X$ and on all intersections of components of $D$. On a slit disk at any finite $a$, each fixed continuation of $J$ satisfies
\begin{equation}\label{growth}
 |J(t)|\le C_a |t-a|^{-1+\epsilon_a}\qquad(\epsilon_a>0).
\end{equation}
The constant can depend on the branch. At an ordinary point each continuation is holomorphic.
\end{theorem}

\section{Proof by moving the cycle}
The exceptional set $S$ of finite critical values in Theorem~\ref{twist} is finite by generic smoothness on the finitely many smooth projective intersections, including $X$. Images of constant components are included. Over a small disk off $S$ the map is smoothly trivial as a pair with $D$. Indeed, local lifts of the two real coordinate fields tangent to every incident component exist by submersivity on the deepest intersection. Patch them by a partition of unity and use properness to lift radial segments.

\paragraph{Continuation.}
Start at a large regular $t$ and view the chosen cycle in $U_t=U\setminus f^{-1}(t)$. Small isotopies of the base supported in regular disks move the omitted point. They lift by the preceding construction and act by the identity off the disk. Transport the dual coefficients along the isotopy. This gives transport of homology classes along paths off $S$. To see that the periods continue analytically, a compact representative at $t_0$ misses all nearby fibers. For sufficiently short motions it gives the same class as its transport in the new complement, by the small isotopy. On this fixed representative the integral is holomorphic in $t$. This also explains why any continuous family of representatives obtained by homotopy in the moving complements gives the same germ locally.

\begin{lemma}\label{avoid}
Fix $a\in S$ and a sufficiently small punctured disk $0<|t-a|<r_0$ containing no other exceptional point. Cut the disk along a ray. For any fixed continuation there, the disk with its cut admits a finite semialgebraic cell partition on each of whose cells transported classes have representatives $\Gamma_t$ given by finitely many continuous semialgebraic families of simplices, with uniformly bounded flat coefficient norms, such that
\[
 |f-t|\ge |t-a|/3\quad\text{on }\Gamma_t,\qquad |f|\le R.
\]
Here $R$ is fixed. Two different cuts suffice for a uniform estimate of a single-valued scalar period on the whole punctured disk.
\end{lemma}
\begin{proof}
Shrink $r_0$ so that $|t-a|<2r_0$ contains no other exceptional point. On the slit disk, transport one initial class, choosing the lift of the scalar germ supplied by its continuation path. The locally trivial family of complements with coefficients pulled back from $U$ gives a homology local system, so the transported class is well defined there. Single-valuedness of the scalar alone need not imply this for the uncut disk. Choose one starting representative and take $R$ larger than its maximum $|f|$ and the closed base disk enlarged by $2r_0$. All transport inside the punctured disk can be supported over $|f|<R$. Put $r=|t-a|$. The disk of radius $r/2$ centered at $t$ is regular. In a trivialization of the pair there, retract its punctured base radially out of the open disk of radius $r/3$, fixing the exterior. Lift this deformation in the product. Thus each transported class can be represented in
\[
 K_t=\{y\in U: |f(y)|\le R,\ |f(y)-t|\ge r/3\}.
\]
Apply Hardt's semialgebraic triviality theorem \cite{hardt} in the form of \cite[Theorem 4.1]{coste} to the family $K_t$ and refine the partition into contractible cells. At one point of each cell choose a finite semialgebraic cycle in $K_t$ for the class just obtained. Such representatives exist by semialgebraic triangulation \cite[Theorem 3.12]{coste} and simplicial homology with local coefficients. For example, the compact image of any representative is contained in a compact semialgebraic subset of $K_t$ obtained by imposing a small positive lower bound on distance to $D$ when needed. Triangulate that subset and use simplicial homology.

Carry the simplices by the Hardt product over the cell. The pulled-back coefficient systems on each simplex times the cell are trivial, and flat extensions respect all face identifications. Unitarity keeps their norms fixed. Along a path in the cell these are continuous deformations in the moving complements, so they compute the chosen branch by the local argument above. Finiteness of the cells gives the asserted uniformity. No matching of representatives across cell boundaries is needed. For a single-valued scalar period apply this construction on two differently slit disks and take the larger bound.
\end{proof}

\paragraph{Normal crossings near $a$.}
Principalize the ideal of $D\cup f^{-1}(a)$ with reduced support, using \cite[Theorem 26]{kol} with empty initial boundary. This gives a projective modification with simple normal crossings total transform, isomorphic off that union. In finitely many relatively compact adapted charts there,
\begin{equation}\label{mon}
 f-a=u(x)\prod_{i=1}^n x_i^{m_i},\qquad
 0<c\le |u|\le C,\qquad m_i\ge0,
\end{equation}
and on the complement of the total transform the lifted form still satisfies \eqref{bound} with positive weights. Indeed, along a new divisor with orders $w_i$ of old coordinates the Jacobian has order at least $\sum w_i-1$ if any $w_i>0$, by expanding the wedge and using a local uniformizer differential at most once. In fact, writing the old boundary coordinates as $x_i=h^{w_i}U_i$ at the generic point, with $h$ a local equation and $U_i$ units, the pulled-back bound has exponent $\ord(\mathrm{Jac})+\sum_{i\le k}(q_i-1)w_i$. Adding one gives a permissible new weight at least $\sum q_iw_i>0$ in that case. If all orders vanish, the Jacobian is regular. The normal crossings description of the total transform gives the simultaneous bound by factoring the boundary coordinates and the Jacobian locally. Charts can be chosen semialgebraic by the algebraic inverse function theorem locally, or by restricting an étale map to a small injective neighborhood.

The portion of a simplex mapped into $f^{-1}(a)$ contributes zero, since on each smooth stratum of that fiber a holomorphic $n$-form restricts to zero. On the remaining part the lift is unique and semialgebraic. One may similarly omit lower-dimensional complex coordinate loci in charts when integrating.

\begin{lemma}\label{proj}
For the representatives of Lemma~\ref{avoid}, some $0<\epsilon<1$ satisfies
\[
 \int_{\Gamma_t}|f-a|^{-\epsilon}\,|\omega|\le C
\]
uniformly, where the integral denotes total absolute pullback over the simplices off $f^{-1}(a)$, including coefficient norms.
\end{lemma}
\begin{proof}
Choose $\epsilon$ so small that $q_i-\epsilon m_i>0$ in all the charts of \eqref{mon}. Away from a neighborhood of the fiber use finitely many charts over $|f|\le R$ with $m_i=0$ in the estimate. Rescale boxes to have radii at most one. On a box
$2^{-k_i-1}<|x_i|\le2^{-k_i}$, $k_i\ge0$, the scalar factor in the integrand is bounded by
\[
 C\prod_i 2^{-k_i(q_i-1-\epsilon m_i)}.
\]
We recall the uniform projection argument of \cite[Lemma 3.4, Remark 3.5 and Corollary 3.6]{longrf}. For the underlying multiplicity inequality and the device of retaining the parameter in the map, see Hanamura, Kimura and Terasoma \cite[Proposition 2.5 and the proof of Proposition 2.8]{hkt}.
Expand the complex volume form into $2^n$ real projections, choosing one real or imaginary coordinate from each $x_i$. For each projection the integral of its absolute Jacobian on the part of a simplex in the box is at most
$C\prod_i 2^{-k_i}$. Indeed, the image lies in a rectangle with these side lengths up to a factor two. The multiplicity at full-rank points is uniformly bounded by semialgebraic uniform finiteness, applied to the projection of the parametrized simplex with $t$ as parameter. More explicitly, let $P_t$ denote the real projection composed with the lifted simplex on its chart domain, without any box restriction. For fixed $t$, on the full-dimensional open $C^1$ pieces a full-rank preimage is an isolated point of $P_t^{-1}(b)$, hence a connected component. Hardt triviality for $(t,x)\mapsto(t,P_t(x))$ bounds the number of components uniformly in both parameters, even for fibers with positive-dimensional parts. Restriction to a box cannot increase the count of these full-rank points. Discard lower-dimensional pieces in the parameter simplex and apply the change-of-variables formula with multiplicity. Explicitly, cover the full-rank locus by countably many open sets of injectivity, subtract earlier sets from later ones, and sum the usual change-of-variables identity on these disjoint measurable pieces. The Jacobian is zero elsewhere on the smooth pieces. This avoids any assumption of a uniform Lipschitz constant.

For clarity about the pairing, the simplices at a cell base point come from one finite simplicial complex. At each fixed parameter the transported map on that complex is continuous semialgebraic. Use a common simplex-preserving semialgebraic reparametrization to make it $C^1$ \cite[Corollary 3.3 and Section 4]{os}. This reparametrization is homotopic to the identity through face-preserving maps by linear interpolation in each simplex. It preserves the class with its transported coefficients. On the full-dimensional smooth pieces change of variables gives exactly the integrals computed above, since a semialgebraic homeomorphism is a diffeomorphism after removing lower-dimensional sets on both sides. Stokes in flat frames gives the usual de Rham pairing. The estimates count the original parametrizations on their smooth pieces, so no uniform bound on the sizes of these subdivisions is used. Multiplying and summing leaves the convergent product of geometric series
$\prod_i\sum_{k\ge0}2^{-k(q_i-\epsilon m_i)}$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{twist}]
On $\Gamma_t$, $r\le3|t-f|$ and $|f-a|\le4|t-f|$. Interpolation gives
\[
 |t-f|^{-1}\le 3^{1-\epsilon}4^\epsilon r^{-1+\epsilon}|f-a|^{-\epsilon}.
\]
Lemma~\ref{proj} proves \eqref{growth}. A single-valued branch on a punctured disk extends across its center, since $(t-a)J(t)$ tends to zero. In particular a rational $J$ has no finite pole and vanishes at infinity, so is zero.

For the quantitative statement let $G(z)=\sum M_jz^j$, so $J(t)=G(1/t)/t$. Its radius is positive by compactness. If $G$ were entire, $J$ would be single-valued on $\C^*$, extend at zero by the estimate (or regularity), and vanish identically. Otherwise a singularity on its convergence circle must be the reciprocal of a nonzero member of $S$. Indeed one can approach an ordinary boundary point from inside along a path avoiding the finitely many reciprocal exceptional points, and the germ continues through that point. The path agrees with the series on the interior by uniqueness. Cauchy--Hadamard finishes the proof. Take $D$ empty and $L$ trivial for Theorem~\ref{main}.
\end{proof}

\subsection*{A second proof for ordinary cycles}
Here is an independent proof of Theorem~\ref{main} that avoids the growth estimate. Following the star construction of \cite[Section 2]{gp}, choose a finite embedded polygonal tree $B\subset\C$ containing all finite critical values, for instance the segments joining them to a generic auxiliary point. Use a point if there are no critical values.

Every class in $H_n(Y,\C)$ comes from $f^{-1}(B)$. To see this, triangulate $X$ by \cite[Theorem 3.12]{coste} compatibly with $f^{-1}(B)$ and the fiber at infinity. The compact subpolyhedron $f^{-1}(B)$ has a neighborhood in $Y$ deforming onto it, as one sees after barycentric subdivision. The subcomplex is then full. On the open set where the sum of its vertex coordinates is positive, discard the other coordinates and normalize the retained ones. Linear interpolation gives the deformation, which avoids the disjoint fiber at infinity. Properness over $\C$ puts the preimage of some sufficiently small closed planar disk neighborhood $N$ of $B$ inside this neighborhood. Such disks of arbitrarily small thickness are obtained by thickening the edges and vertices of a tree. Between $\partial N$ and a large circle enclosing $N$ and the image of a representative is a closed annulus free of critical values. Lift an annular collar contraction onto the inner boundary, fixing its preimage, by the proper smooth bundle there. This pushes the representative into $f^{-1}(N)$, and the neighborhood deformation finishes the claim.

Represent the resulting class by a finite triangulated cycle on $f^{-1}(B)$. Pushing its integration against $\omega$ to $B$ gives a finite complex measure $\nu$ without atoms. Indeed each fiber decomposes into smooth complex strata of dimension at most $n-1$, on which $\omega$ restricts to zero. For any fixed fiber use compatible semialgebraic pieces on the simplices to justify this restriction. Near infinity $J$ is the Cauchy transform of $\nu$. If this germ is rational, it agrees with the rational function off $B$ by connectedness, with no poles there. Since $B$ has planar measure zero, the two agree almost everywhere. The transform is locally integrable by Fubini, so any pole is simple. In distributions $\partial_{\bar t}(1/t)=\pi\delta_0$. Indeed for a compactly supported smooth test function $\phi$, Green's formula on $|t|>r$ gives
\[
 -\int_{|t|>r}\frac{\partial_{\bar t}\phi(t)}{t}\,dA(t)
 =\frac1{2i}\int_{|t|=r}\frac{\phi(t)}t\,dt\longrightarrow\pi\phi(0),
\]
with the circle oriented counterclockwise. Translation and Fubini show that $\pi\nu$ is a sum of point masses. Thus $\nu=0$.

In fact, if the moment series were entire, its transform $G(1/t)/t$ would agree with the Cauchy transform off $B\cup\{0\}$. Taking $\partial_{\bar t}$ on $\C^*$ already forces $\nu$ to be supported at zero, again impossible for a nonzero atomless measure. Ordinary-point continuation as above gives the critical-value assertion. This argument uses properness on $Y$. One cannot automatically retract cycles in $Y\setminus D$ onto the inverse image of the tree.

\section{Products of beta laws and angular variables}
Let $u_i$ have independent beta laws with densities
$u_i^{a_i-1}(1-u_i)^{b_i-1}/B(a_i,b_i)$ on $(0,1)$. On the ring
$A=\C[u_1,\ldots,u_d,z_1^{\pm1},\ldots,z_s^{\pm1}]$
write $T(F)=\mathbb E[\CT_z F]$ and let $P(F)$ be the convex hull of the angular exponents with nonzero polynomial coefficients. Allow $s=0$, when $P(F)=\{0\}$ for $F\ne0$. Put $P(0)=\varnothing$.

\begin{theorem}\label{beta}
Suppose $a_i,b_i>0$ are real and $a_i+b_i\le1$ for every $i$. Then
\[
 T(F^m)=0\text{ for all large }m\quad\Longleftrightarrow\quad 0\notin P(F).
\]
In the latter case $T(GF^m)=0$ eventually for each $G\in A$. If $0\in P(F)$ and the part of $F$ on the smallest face containing zero is nonconstant, $\sum_{m\ge0}T(F^m)z^m$ is nonrational with finite positive radius.
\end{theorem}
\begin{proof}
Separation proves the assertions when $0\notin P(F)$. Otherwise retain just the terms on the smallest face containing zero. A supporting functional shows that this preserves constant terms of every power. In a basis of the lattice generated by the remaining angular weights, zero is interior. The basis change is made on the support lattice itself. It preserves exactly the relations with sum zero, even if the lattice is not saturated. From here $d,s$ denote the reduced dimensions. Drop unused beta variables. A nonzero constant has no vanishing powers, so assume the reduced $F$ is nonconstant.

On $(\PP^1)^{d+s}$ use the boundary of the open product
$V=(\C\setminus\{0,1\})^d\times(\C^*)^s$ and the multivalued form
\[
 \omega=\bigwedge_i u_i^{a_i-1}(1-u_i)^{b_i-1}du_i
 \ \wedge\bigwedge_j dz_j/z_j.
\]
Its branches differ by unitary constants. Take the product of Pochhammer commutators about $0,1$ with the unit circles. Each commutator has trivial total monodromy, since the character has rank one. Load each path with the dual flat coefficient giving the chosen branch at its start and transport that coefficient around the path. The two endpoint coefficients agree, producing a twisted cycle. For the loop order $1+,0+,1-,0-$ at a base point in $(0,1)$ with initial positive branch, Pochhammer's formula \cite[Eq.~5.12.12]{dlmf} gives the beta integral times
$(1-e^{2\pi i a_i})(1-e^{2\pi i b_i})$, independent of any nonnegative integer shift of $a_i$. Reversing the commutator changes the sign, which cancels on normalization. Indeed, on collapsing the loops the interval traversals have the corresponding alternating branch factors and the endpoint arcs contribute $O(\rho^{a_i})$ and $O(\rho^{b_i})$ at radius $\rho$. Both shapes lie strictly between zero and one. Consequently the product period is nonzero, and dividing by it gives exactly $T(F^m)$ for the periods of $F^m\omega$.

Resolve $F$ as a map to $\PP^1$ with simple normal crossings total boundary, leaving $V$ unchanged, and denote the resulting morphism by $f$. Write $F$ as a ratio of multihomogeneous sections of the same multidegree, with denominator nonvanishing on $V$. Principalize the ideal locally generated by these two sections, using the original boundary in \cite[Theorem 26]{kol}. The modification is an isomorphism on $V$. Dividing both pulled-back sections by a local generator gives a pair without common zeros, hence the required morphism. The original weights in \eqref{bound} at $u_i=0,1,\infty$ are $a_i,b_i,1-a_i-b_i$, respectively, and at either angular endpoint they are zero. All are nonnegative. We show that every divisor of weight zero lies over infinity. This is the boundary check that permits equality in the shape condition.

Let $E$ be a boundary divisor upstairs. Take the original boundary coordinates $x_1,\ldots,x_k$ vanishing at its generic center, and let $y$ be the remaining original coordinates. Write $x_i=h^{w_i}U_i$ with $h$ a uniformizer at $E$, $w_i>0$ and $U_i$ units. In logarithmic coordinates the original form is, up to a locally bounded unit of bounded inverse,
\[
 \left(\prod x_i^{q_i}\right)
 \bigwedge_i d\log x_i\wedge\bigwedge_j dy_j.
\]
The logarithmic wedge has at worst a simple pole. More precisely the exponent plus one along $E$ equals $1+\ord_E(\text{logarithmic wedge})+\sum_i q_i w_i$. Thus weight zero requires all $q_i=0$ and a nonzero residue of this wedge. In particular the only incident beta endpoints are infinities. Complete a basis $b_2,\ldots,b_k$ of the integral kernel of $w$ to a unimodular basis with first vector pairing to $\gcd(w_i)$. Changing logarithmic coordinates in that basis gives residue, up to a nonzero factor,
\[
 \bigwedge_{i=2}^k d\log \overline{U}^{b_i}\wedge\bigwedge_j d\bar y_j.
\]
The indicated $k-1$ monomials and the remaining coordinates are therefore algebraically independent in the residue field. Here bars denote reduction at $E$.

Write $D_i=-\ord_E u_i\ge0$ and $v_j=\ord_E z_j$. These vectors are not both zero. The independence just proved gives
\[
 \ord_E f=\min_{[u^\alpha z^\mu]F\ne0}
       (v\cdot\mu-D\cdot\alpha).
\]
Indeed, divide the terms of minimum order by one of them. Distinct ratios reduce to distinct Laurent monomials in the displayed independent elements, since the incident exponent differences lie in $\ker w$ and all other exponents are recorded by $y$. Hence they cannot cancel. If $v\ne0$, interiority gives a negative angular pairing. Otherwise some $D_i>0$ and that variable occurs. In either case the minimum is negative. Thus a zero-weight divisor is vertical over infinity, as claimed. Factoring the pulled-back coordinates and Jacobian along the normal crossings boundary now gives \eqref{bound} everywhere over finite values. Theorem~\ref{twist} proves the result.
\end{proof}

\subsection*{An independent check of the boundary in Theorem~\ref{beta}}
There is a second way to rule out weight zero. Write $|\omega|^2$ for the positive ambient volume density given in complex coordinates by the squared coefficient times Euclidean volume. We show that
\[
 \int_{V\cap\{|F|\le R\}} |\omega|^2<\infty\qquad (R>0)
\]
for the reduced nonconstant polynomial. In a normal crossings model the local density is a bounded positive unit times $\prod |x_i|^{2(q_i-1)}$ times volume, by factoring the coordinates and Jacobian. Integrability near a general point of each divisor over finite values therefore forces $q_i>0$, including for exceptional divisors. The change of variables is an isomorphism on $V$.

Use $|u_i|\le2$ as the inner region ($k_i=0$), and $2^{k_i}<|u_i|\le 2^{k_i+1}$ for $k_i\ge1$. For $z_j$ use $2^{l_j}<|z_j|\le2^{l_j+1}$ with $l_j\in\Z$. Scale by these powers of two. The resulting densities have uniformly bounded $L^p$ norms on fixed bounded boxes for some $p>1$. Indeed the inner singularities have powers $2(a_i-1),2(b_i-1)>-2$, the outer factors cost at most a constant times $2^{2k_i(a_i+b_i-1)}\le1$, and the angular factors are scale invariant.

The largest scaled coefficient has modulus at least $c2^{\delta(\sum k_i+\sum|l_j|)}$ for some $c,\delta>0$. The maximum of $k\cdot\alpha+l\cdot\mu$ over the support is strictly positive on the compact unit slice $k\ge0$, by angular interiority if $l\ne0$ and occurrence of every radial variable otherwise. Clear negative angular powers in the scaled coordinates, at bounded cost on the annuli, and normalize by the largest coefficient.

On a fixed bounded box the volume where a polynomial of bounded degree and maximum coefficient one has modulus at most $\eta$ is $O(\eta^\theta)$ for some uniform $\theta>0$, $0<\eta<1$. Here is a direct proof. For a single complex variable of degree at most $b\ge1$, a set of area $A>0$ contains $b+1$ points separated by $c_b\sqrt A$, by successively excluding disks. Interpolation bounds all coefficients by $C_b\eta A^{-b/2}$. In several variables choose a coefficient polynomial in the remaining variables with maximum coefficient one. Exclude the set where it has modulus below $\sqrt\eta$ by induction. On other slices use the one-variable estimate after normalizing the slice by its largest coefficient. This proves the bound by Fubini. H\"older's inequality now gives exponential decay in $\sum k_i+\sum|l_j|$ outside finitely many boxes, which is summable. This verifies the boundary step even when leading terms cancel on a proper subvariety.

\section{Arithmetic extension and consequences}
\begin{corollary}\label{arith}
Suppose all shapes are positive nonintegral rationals with common denominator $N$. If one unit $\ell$ modulo $N$ satisfies
\[
 \{\ell a_i\}+\{\ell b_i\}\le1\qquad\text{for every }i,
\]
the vanishing equivalence and multiplier assertion of Theorem~\ref{beta} hold. This includes pairs whose individual common denominators are pairwise coprime across coordinates.
\end{corollary}
\begin{proof}
Write $(x)_j=\prod_{h=0}^{j-1}(x+h)$ and let $\{x\}$ denote the fractional part. The normalized moment of order $j$ is $(a_i)_j/(a_i+b_i)_j$ by Euler's integral \cite[Eq.~5.12.1]{dlmf}. Use the block reduction of \cite[Theorem 4]{long} independently in each variable. Write $A_i=\{\ell a_i\}$, $B_i=\{\ell b_i\}$ and let $T'$ use shapes $A_i,B_i$. For $p\ell\equiv1\pmod N$ and large $p$, the positions of the factors divisible by $p$ in the first block of $(a_i)_k/(a_i+b_i)_k$, indexed from zero, are
\[
 p A_i-a_i,\qquad p(A_i+B_i)-(a_i+b_i).
\]
These positions are $p\mathfrak D_p(x)-x$ for $x=a_i,a_i+b_i$ respectively, where $\mathfrak D_p$ is Dwork's map \cite[Section 3]{drr}. The second uses representative $1$ at an integral sum. The first position is strictly earlier for large $p$. For any fixed $H$ the ratios are therefore $p$-integral through $k=Hp$, since none of the factors has valuation above one there for large $p$. Cancelling the nonmultiples in each complete block gives
\[
 \frac{(a_i)_{jp}}{(a_i+b_i)_{jp}}
 \equiv \frac{(A_i)_j}{(A_i+B_i)_j}\pmod p
 \quad(0\le j\le H).
\]

Suppose $T(F^m)=0$ eventually. Fix $k\ge1$ and write $R=F^k$. If $T'(R)\ne0$, specialize the coefficients to algebraic numbers preserving this inequality and all vanishing identities, by taking a closed point of the finitely generated rational coefficient algebra with $T'(R)$ inverted. At places above infinitely many such primes by Dirichlet's theorem \cite[Theorem 18.1]{sut}, the coefficients are integral and $T'(R)$ is a unit. With $H$ bounding the individual degrees of $R$, Frobenius, the block congruences and angular extraction give
$0=T(R^p)\equiv T'(R)^p\ne0$
in the residue field. Thus $T'(F^k)=0$ on the original coefficients for every $k\ge1$. Apply Theorem~\ref{beta}. Separation gives the converse and the multiplier assertion. For the coprime case choose $1$ or $-1$ separately for each pair and use the Chinese remainder theorem.
\end{proof}

\begin{corollary}
For independent unit-rate Gamma variables with positive real shapes $\beta_1,\ldots,\beta_k$ of sum at most one, every nonzero homogeneous complex polynomial has infinitely many nonzero power moments. Every nonconstant polynomial function on the corresponding Dirichlet simplex has a nonrational moment series.
\end{corollary}
\begin{proof}
For independent unit-rate Gamma variables $X,Y$ of shapes $a,b$, substitute $X=rs$, $Y=(1-r)s$. The Jacobian is $s$ and the joint density becomes
\[
 \frac{r^{a-1}(1-r)^{b-1}}{B(a,b)}\,
 \frac{s^{a+b-1}e^{-s}}{\Gamma(a+b)}.
\]
Thus the ratio and sum are independent. For $k\ge2$, combine the variables from the last pair backwards. Inductively all ratios already formed are independent of the current sum and the still unused variables. The independent beta variables have shapes $(\beta_i,\sum_{j>i}\beta_j)$ for $i<k$, and the simplex coordinates are $u_i\prod_{j<i}(1-u_j)$ with last coordinate $\prod_{j<k}(1-u_j)$. These are the Gamma variables divided by their total, and hence have the Dirichlet law. Indeed the change from the $k$ original variables to the total $s$ and the first $k-1$ proportions has inverse Jacobian $s^{k-1}$, giving the simplex density proportional to $\prod_i x_i^{\beta_i-1}$. This map covers the open simplex, so nonconstant functions stay nonconstant. For a homogeneous form $F$ of degree $e$, the Gamma moment equals the simplex moment times $(\sum\beta_i)_{em}$ by independence of the sum and proportions. A nonzero homogeneous form cannot vanish identically on the simplex by scaling, and nonzero constants are immediate. The case $k=1$ is direct.
\end{proof}

\section{Checks and limits}
\paragraph{A nonbounding cycle.}
On the elliptic curve $y^2=x^3-x$, take $f=x$, $\omega=dx/y$ and the oval over $[-1,0]$. Its period is nonzero, so the oval does not bound in the projective curve. Orient the oval so that $x$ increases on the upper sheet. The moments are
$(-1)^m B(m/2+1/4,1/2)$ by $u=-x$, then $v=u^2$. The growth rate is $1$, as predicted.

\paragraph{Sharp boundary and logical scope.}
On $\PP^1$ with $f=x$, the unit circle and $dx/(2\pi i x)$ give $J(t)=1/t$ at infinity. This form has weight zero over the finite value zero. Thus replacing the strict local condition by nonnegativity would fail. The nonconstant assumption is also necessary. For a reduced constant the series is geometric. The arithmetic reduction only transfers vanishing and makes no claim of nonrationality outside the geometric range.

The product with pairs $(1/3,1/3)$ and $(2/3,2/3)$ fails the common-unit test since the two units exchange the two pairs. It lies outside Theorem~\ref{beta} as well. This is a limitation of these criteria, not a counterexample to Rudge's question. No unrestricted Jacobi or nonhomogeneous Gamma theorem is asserted.

\section*{Methodology and disclosure}
OpenAI ChatGPT (Codex) developed the arguments, drafted the text, searched the literature, reviewed the proofs and wrote the accompanying Python checks. The text is primarily AI-generated. No part has been checked and understood by a human at submission. The scripts use exact rational arithmetic, SymPy and mpmath for examples and numerical comparisons. The proofs do not depend on these checks. The \href{https://github.com/long-mathematics/moment-vanishing/tree/main/periods}{source, checks and audit} are available on GitHub.

\end{document}